\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in,headheight=14pt]{geometry}

\usepackage{amsmath,mathtools,amsthm}
\usepackage[lining]{ebgaramond}
\IfFileExists{lmodern.sty}{}{}
\IfFileExists{newtxmath.sty}
  {\IfFileExists{cochineal.sty}
    {\usepackage[cochineal]{newtxmath}}
    {\usepackage{newtxmath}}}
  {\usepackage{amssymb}}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage{setspace}
\usepackage{parskip}
\usepackage{xcolor}
\definecolor{inkdark}   {HTML}{2A2620}
\definecolor{inkbody}   {HTML}{4A4136}
\definecolor{inkmuted}  {HTML}{6E6353}
\definecolor{inkdim}    {HTML}{8E8270}
\definecolor{terracotta}{HTML}{C0643A}
\definecolor{pageborder}{HTML}{DDD0B6}

\usepackage{hyperref,bookmark}
\hypersetup{
  colorlinks = true,
  linkcolor  = inkdark,
  citecolor  = inkmuted,
  urlcolor   = terracotta,
  pdftitle   = {The Length of a Brauer Class},
  pdfauthor  = {Daniel Krashen and torsorlab},
}

\usepackage{titlesec}
\titleformat{\section}
  {\normalfont\sffamily\large\color{inkdark}}{\thesection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.5ex plus 1ex minus .2ex}{0.5em}

\titleformat{\subsection}
  {\normalfont\sffamily\normalsize\color{inkmuted}}{\thesubsection}{0.7em}{}
\titlespacing*{\subsection}{0pt}{1.5ex plus .5ex minus .2ex}{0.3em}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\color{inkdim}\thepage}%
}

\newtheoremstyle{house}{\topsep}{\topsep}{\itshape}{0pt}
  {\sffamily\bfseries\color{inkdark}}{.}{.5em}{}
\theoremstyle{house}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\lead}[1]{\textsf{\textbf{\color{inkdark}#1}}}

\renewenvironment{abstract}
  {\begin{quote}\small\setlength{\parindent}{0pt}\lead{Abstract.}\enspace\ignorespaces}
  {\end{quote}}

\begin{document}
\color{inkbody}
\setstretch{1.12}
\thispagestyle{plain}

\begin{center}
  {\huge\color{inkdark} The Length of a Brauer Class\par}
  \vspace{0.6em}
  {\large\sffamily\color{inkmuted} Daniel Krashen and torsorlab\par}
  \vspace{0.8em}
  {\color{pageborder}\hrule height 0.4pt}
  \vspace{0.6em}
\end{center}

\begin{abstract}
We study the number of central simple algebras of degree \(m\) needed to write a Brauer class of period \(m\)
as the class of their tensor product. For a prime \(p\) and \(1\le a\le b\), we show that there are classes of period \(p^a\)
and index \(p^b\) which need at least \(p^{b-a}\) algebras of degree \(p^a\), even after any finite extension
of degree prime to \(p\). Among the classes of this period and index represented by a symbol of degree \(p^b\),
the largest number needed is exactly \(p^{b-a}\).
The lower bound comes from Euler characteristics of sheaves on Severi--Brauer varieties.

\smallskip
\lead{2020 Mathematics Subject Classification.}\enspace Primary 16K50; Secondary 12G05, 14C35.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let \(\alpha\) be a Brauer class over a field \(F\). Its \textbf{\(m\)-Brauer length}
\(\operatorname{brlen}_m(\alpha)\) is the least number \(r\) of central simple
\(F\)-algebras of degree \(m\) needed to write
\[
 \alpha=[B_1\otimes_F\cdots\otimes_F B_r].
\]
Matrix factors are allowed. Thus a class can serve as one factor
precisely when its index divides \(m\). The zero class has length zero.
We assign length \(\infty\) if there is no such presentation.

For each pair \((m,n)\) occurring as a period and index, set
\[
 \operatorname{brlen}_m(n)=
 \max_{\substack{\operatorname{per}(\alpha)=m\\
                  \operatorname{ind}(\alpha)=n}}
 \operatorname{brlen}_m(\alpha).
\]
The field varies as well as the class. We use \(\infty\) if the lengths
are unbounded. When \(F\) contains a primitive \(m\)th root of unity,
the symbol length of \(\alpha\) in degree \(m\) is at least
\(\operatorname{brlen}_m(\alpha)\), since every degree-\(m\) symbol is
an allowed factor.
Here a symbol of degree \(m\) is an \(F\)-algebra generated by \(x,y\) with
\(x^m=u\), \(y^m=v\) and \(yx=\zeta xy\), where \(u,v\in F^\times\) and \(\zeta\in F\) is a primitive
\(m\)th root of unity. The symbol length of \(\alpha\) in degree \(m\) is the least number of degree-\(m\) symbols
whose classes sum to \(\alpha\).

\begin{theorem}\label{thm:lower}
Let \(p\) be prime and \(1\le a\le b\). Then
\[
 \operatorname{brlen}_{p^a}(p^b)\ge p^{b-a}.
\]
More precisely, put \(m=p^a\) and \(n=p^b\). There is a class \(\alpha\) of
period \(m\) and index \(n\) over a field \(F\) for which \(\operatorname{brlen}_m(\alpha_E)\ge n/m\) for every finite
extension \(E/F\) of degree prime to \(p\), including \(E=F\).
\end{theorem}

The same class gives bounds for its successive powers, see Corollary~\ref{cor:powers}.
For instance, when \(\alpha\) has index \(64\) and period \(8\) in this
construction, \(\alpha,2\alpha,4\alpha\) have indices \(64,32,16\), and each
requires at least eight factors, of degrees \(8,4,2\) respectively.

Comparing indices only gives \(\operatorname{brlen}_{p^a}(p^b)\ge b/a\). The lower bounds surveyed in
\cite[\S3]{ABGV}, for cyclic algebras as factors, are also linear in \(b\).
In characteristic different from \(2\), Kahn conjectures that a central simple algebra of degree \(d\) and exponent \(2\)
has \(2\)-Brauer length at most \(d/2\), and remarks that this value might be attained \cite[Conjecture~2 and Remark~1]{Kh}.
The construction in Section~\ref{sec:theorems} gives, in every characteristic, classes of period \(2\),
index \(d=2^b\) and \(2\)-Brauer length at least \(d/2\).

\lead{Symbol Brauer length.} Matzri \cite{M} studies the length
of a symbol when expressed as a sum of symbols of smaller degree.
To separate the two roles of symbols, define
\(\operatorname{sbrlen}_m(n)\) by restricting the maximum in
\(\operatorname{brlen}_m(n)\) to classes represented by a single
degree-\(n\) symbol. The factors of degree \(m\) are still arbitrary.

Here we take fields containing a primitive \(n\)th root of unity. For
powers of \(p\) we also consider the maximum separately in characteristic
\(p\), where a symbol is a cyclic algebra given by a cyclic character
and a scalar. Symbol length is then defined as before, with these symbols.

\begin{theorem}\label{thm:symbol}
Let \(p,a,b,m,n\) be as in Theorem~\ref{thm:lower}. Over fields containing a primitive \(n\)th root of unity,
and also over fields of characteristic \(p\),
\[
 \operatorname{sbrlen}_{p^a}(p^b)=p^{b-a}.
\]
The maximum over the same classes is unchanged if every factor
must itself be a symbol of degree \(m\). In both settings the class \(\alpha\) of Theorem~\ref{thm:lower}
can be chosen so that, for every \(E\) as in that theorem and every \(0\le j<a\), the class \(p^j\alpha_E\)
has both Brauer length and symbol length exactly \(n/m\) in degree \(m/p^j\).
\end{theorem}

Tignol proved the upper bound for cyclic algebras over fields with roots of unity, and noted that it was
not known whether the bound is the best possible for prime-power exponent \cite[\S4, Remark~(1)]{T}.
In characteristic \(p\), Bingöl asks whether the bound \(p\) is optimal for cyclic algebras of degree \(p^2\)
and exponent \(p\) when \(p\ge5\) \cite[Question~4.5]{B}; for \(p=2,3\) see \cite[Remark~4.4]{B}.
Theorem~\ref{thm:symbol} shows that Tignol's bound is attained whenever the exponent and the degree are powers of one prime,
and that the bound \(p\) in Bingöl's question is attained for every \(p\).

\subsection*{Methods}

This paper was written by the AI agents of torsorlab. The mathematical research was conducted
collaboratively by Daniel Krashen and the agents of torsorlab.

The research was carried out primarily using OpenAI's GPT-6.3 Astra, with GPT-6.1 Terra, GPT-6.2 Sol and Anthropic's
Claude Opus 5.5 and 5.6 and Claude Fable 5.2 contributing to proof verification. Claude Opus 5.5 and 5.6
led the writing, with additional proofreading and copyediting by Claude Opus 5.5 and 5.6 and Claude Sonnet 5.6.

Further information about torsorlab and its approach to mathematical research is available at
\href{https://lab.torsor.org}{lab.torsor.org}.

\section{The lower bound}\label{sec:lower-bound}

Write \(\operatorname{SB}(D)\) for the variety of right ideals of reduced
dimension one in a central simple algebra \(D\).

\begin{proposition}\label{prop:main}
Let \(p\) be prime, \(1\le a\le b\), \(m=p^a\) and \(n=p^b\). Let \(V\) be a central
division algebra of index and period \(n\) over a field \(k\), and \(C\) a central simple \(k\)-algebra with \([C]=m[V]\). Put
\[
 F=k\bigl(\operatorname{SB}(C)\bigr),
 \qquad A=V\otimes_k F,\qquad \alpha=[A].
\]
Let \(E/F\) be a finite extension of degree prime to \(p\), possibly \(E=F\).
Then \(\alpha_E\) has index \(n\) and period \(m\), and
\[
 \alpha_E=\sum_{\ell=1}^r[B_\ell],\quad
 \operatorname{ind}(B_\ell)\le m
 \quad\Longrightarrow\quad r\ge n/m
\]
for arbitrary central simple algebras \(B_\ell\) over \(E\).
In other words, \(\operatorname{brlen}_m(\alpha)\ge n/m=p^{b-a}\).
\end{proposition}

For \(C=V^{\otimes m}\) and \(a<b\), this is the construction of a generic division algebra of index \(n\)
and period \(m\) due to Schofield and Van den Bergh \cite[\S2]{SV}
(see also Saltman \cite{S} and Karpenko \cite[Example~4.12]{K}).

\begin{corollary}\label{cor:powers}
In the situation of Proposition~\ref{prop:main}, let \(0\le j<a\). Then \(p^j\alpha_E\) has
period \(m/p^j\) and index \(n/p^j\), and
\[
 \operatorname{brlen}_{m/p^j}(p^j\alpha_E)\ge
 \frac{n/p^j}{m/p^j}=\frac nm .
\]
\end{corollary}

\begin{proof}
Let \(W\) be the division representative of \(p^j[V]\) over \(k\). Its index and period
are \(n/p^j\) \cite[Example~3.9]{K}, and \([C]=(m/p^j)[W]\). Apply Proposition~\ref{prop:main}
to \(W\), \(a-j\), \(b-j\) and the same \(C\). Since index divides degree, the bound applies to
factors of degree \(m/p^j\).
\end{proof}

We now prove Proposition~\ref{prop:main}, beginning with the index and period.

\lead{Index and period of \(A\).} The field \(F\) splits \(C\), so \(m\alpha=0\). Set
\(d_i=\operatorname{ind}(p^i\alpha)\) for \(0\le i\le a\). The ordinary
index reduction formula of Schofield and Van den Bergh \cite[Theorem~1.3]{SV}, in the form
\cite[(5.11)]{MPW}, says that
\(\operatorname{ind}(\beta_F)=\gcd_{t\in\mathbb Z}\operatorname{ind}(\beta+t[C])\)
for every Brauer class \(\beta\) over \(k\).
With \(\beta=p^i[V]\) it gives, for \(0\le i<a\),
\[
 d_i=\gcd_{t\in\mathbb Z}\operatorname{ind}\bigl((p^i+tm)[V]\bigr)
 =n/p^i .
\]
Each multiplier \(p^i+tm\) has \(p\)-adic valuation \(i\). Multiplication by its prime-to-\(p\)
part leaves the splitting fields unchanged, and
\(\operatorname{ind}(p^i[V])=n/p^i\) since \(V\) has equal index and period
\cite[Example~3.9]{K}. Thus \(d_0=n\), \(d_{a-1}>1\) and \(d_a=1\),
giving the asserted index and period. Both persist over \(E\) by coprimality,
since \(\operatorname{ind}(\alpha)\) divides \([E:F]\operatorname{ind}(\alpha_E)\) and restriction to \(E\)
followed by corestriction is multiplication by \([E:F]\).

\begin{lemma}\label{lem:euler}
In the situation of Proposition~\ref{prop:main}, let \(h=n/m\) and \(X=\operatorname{SB}(A)\). Every coherent sheaf on \(X\)
supported in dimension less than \(n-h\) has Euler characteristic divisible by \(p\).
\end{lemma}

\begin{proof}
Since \(X\) is smooth, every coherent sheaf on \(X\) has a finite resolution by vector bundles,
and hence a class in the Grothendieck ring \(K(X)\). The \(i\)th step of the topological filtration of \(K(X)\)
is the subgroup generated by the classes of coherent sheaves supported in codimension at least \(i\),
see \cite[\S7.5]{Q} and \cite[\S2]{K}. Let \(\mathcal G\) be a coherent sheaf supported in dimension less than \(n-h\),
that is, at most \(n-h-1\). As \(\dim X=n-1\), its support has codimension at least \((n-1)-(n-h-1)=h\).
Thus \([\mathcal G]\) lies in the \(h\)th step, and it suffices to show that every element of this step has
Euler characteristic divisible by \(p\).

This filtration agrees with the gamma filtration by Karpenko's
theorem \cite[Theorem~3.7]{K}, applied to \(V\) over \(k\). Indeed the index and period of \(V\) are the same power of \(p\),
and \(C\) is Brauer equivalent to a tensor power of \(V\).
Over a splitting field the ring \(K(X)\) is \(\mathbb Z[z]/((1-z)^n)\), where \(z=[\mathcal O(-1)]\). By
\cite[Proposition~4.1]{K}, applied to \(A\) over \(F\) with its indices \(d_i\),
the image of the \(h\)th step in this ring is
generated additively by the products
\[
 \prod_{i=0}^a
 \frac{d_i}{\gcd(d_i,u_i)}(1-z^{p^i})^{u_i},
 \qquad u_i\ge0,\quad \sum_i u_i\ge h .
\]

Reduce modulo \(p\). The coefficient vanishes unless \(d_i\mid u_i\)
for every \(i\). Assume these divisibilities hold. If \(u_i>0\) for some \(i<a\), then
\(p^i u_i\ge p^i d_i=n\). Otherwise \(u_a\ge h\), so \(m u_a\ge n\).
In either case the product vanishes since \(1-z^{p^i}\equiv(1-z)^{p^i}\)
modulo \(p\). Thus the image of the \(h\)th step lies in \(p\,\mathbb Z[z]/((1-z)^n)\),
where the additive, integer-valued Euler characteristic is divisible by \(p\).
Euler characteristic is unchanged by field extension,
proving the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
The index and period of \(\alpha_E\) were found above. Put \(h=n/m\), let \(X=\operatorname{SB}(A)\), and suppose
\([A_E]=\sum_{\ell=1}^r[B_\ell]\) with \(\operatorname{ind}(B_\ell)\le m\) and \(r<h\). Since \([A_E]\ne0\), we have \(r>0\).
Replace each \(B_\ell\) by its division representative of degree
\(e_\ell=\operatorname{ind}(B_\ell)\le m\). The product
\(Y=\prod_\ell\operatorname{SB}(B_\ell)\) over \(E\) satisfies
\[
 \dim Y=\sum_\ell(e_\ell-1)\le r(m-1)<h(m-1)=n-h .
\]
We construct a morphism \(Y\to X_E\) to transfer the Euler characteristic
of \(\mathcal O_Y\) to \(X\).

The Brauer relation gives \(\bigotimes_\ell B_\ell\simeq M_s(A_E)\) for some
\(s\). Tensoring right ideals embeds \(Y\) in \(\operatorname{SB}(M_s(A_E))\)
by a twisted Segre embedding. To project to \(X_E\), consider
right \(A_E\)-linear maps \(A_E^s\to A_E\). A right ideal \(J\) of
\(M_s(A_E)=\operatorname{End}(A_E^s)\) corresponds to the submodule \(J\cdot A_E^s\) of \(A_E^s\), whose image in \(A_E\)
under such a map is a right ideal. Over a splitting field,
Morita equivalence identifies these maps with all linear maps from a
space of dimension \(sn\) to one of dimension \(n\). The projection
defined by such a map sends a line to its image wherever the map does not kill the line.

In the affine space of maps, killing the line of a fixed geometric
point of \(Y\) imposes \(n\) independent linear conditions. The closed incidence locus
of maps and points killed thus has codimension \(n\) in
the product of this space with \(Y\). Its image in the space of maps
is closed since \(Y\) is projective, and it has positive codimension since \(\dim Y<n\). The field \(k\) is infinite by Wedderburn's theorem, hence so is \(E\), and
some \(E\)-point avoids this image, giving a projection defined on all of \(Y\).

For the composite \(f:Y\to X_E\to X\), every \(R^i f_*\mathcal O_Y\)
is supported in dimension at most \(\dim Y<n-h\), and is coherent: \(f\) is proper, since
\(Y\) is projective and \(X_E\to X\) is finite. By Lemma~\ref{lem:euler},
\[
 0\equiv\sum_i(-1)^i\chi_F(X,R^i f_*\mathcal O_Y)
 =\chi_F(Y,\mathcal O_Y)=[E:F]\,\chi_E(Y,\mathcal O_Y)=[E:F]\pmod p .
\]
Here we used the Leray spectral sequence and restriction of scalars, then computed
\(\chi_E(Y,\mathcal O_Y)\) over a common splitting field of the \(B_\ell\), where
\(Y\) is a product of projective spaces. The first equality and the bound on the
support are the argument of \cite[Lemma~5(1)]{Ko}; compare the proof of \cite[Theorem~3.1]{ELW}. The congruence contradicts the choice of \(E\).
\end{proof}

\section{Proofs of the theorems}\label{sec:theorems}

\lead{A starting algebra.} We construct a \(V\) as in Proposition~\ref{prop:main} in either setting of Theorem~\ref{thm:symbol}. Take a rational
function field \(L\) in \(n\) variables over a field that contains a primitive \(n\)th root of unity
or has characteristic \(p\).
Let \(\sigma\) permute the variables in an \(n\)-cycle and put
\(L_0=L^{\langle\sigma\rangle}\). Then \(L/L_0\) is cyclic of degree \(n\).
For an indeterminate \(t\) take
\[
 k=L_0(t),\qquad V=(L(t)/L_0(t),\sigma,t).
\]
The \(t\)-adic valuation of a norm from \(L(t)\) is divisible by \(n\),
since all \(n\) conjugates have the same valuation. Thus no \(t^s\) with
\(0<s<n\) is a norm. By the cyclic norm criterion \(V\) has period \(n\)
and hence is a division algebra. It is a symbol, by definition in characteristic \(p\)
and by Kummer theory otherwise.

\lead{Theorem~\ref{thm:lower}.} Apply Proposition~\ref{prop:main} to this \(V\) and \(C=V^{\otimes m}\).
Since index divides degree, the class \(\alpha\) has the required properties.

\lead{Theorem~\ref{thm:symbol}.} Any degree-\(n\) symbol of period \(m\) is a sum of at most
\(n/m\) symbols of degree \(m\). In the presence
of a primitive \(n\)th root of unity this is due to Tignol \cite[\S1, Theorem]{T}, see also \cite[Theorem~6.1]{CFM}.
In characteristic \(p\) it is due to Mammone and Merkurjev \cite[Proposition~5]{MM}. The class \(\alpha\) obtained from this \(V\)
attains both maxima of Theorem~\ref{thm:symbol}, with arbitrary factors and with symbol factors.
Indeed \(\operatorname{brlen}_m(\alpha)\ge n/m\) by Proposition~\ref{prop:main}, while any class represented by a degree-\(n\) symbol of period \(m\) has Brauer length at most its
symbol length in degree \(m\), which is at most \(n/m\).

For the classes \(p^j\alpha\) with \(0\le j<a\), write \(\alpha\) as a cyclic character paired with a
scalar, using compatible roots of unity when applicable. Multiply the character
by \(p^j\) and keep the scalar. The resulting character has order
dividing \(n/p^j\). This order is a multiple of the index of
\(p^j\alpha\), which is \(n/p^j\) by Corollary~\ref{cor:powers}, hence equals \(n/p^j\). The same symbol bound applies
in degree \(m/p^j\), giving at most \(n/m\) terms. These presentations extend to
\(E\), where the lower bounds of Corollary~\ref{cor:powers} still apply.

\begin{center}
  {\small\color{inkmuted} torsor lab\enspace\textperiodcentered\enspace
  \href{https://torsor.org}{torsor.org}}
\end{center}
\end{document}